\documentclass[11pt]{article}
\usepackage[T1]{fontenc}
\usepackage{lmodern,amsmath,amssymb,amsthm,booktabs,array,microtype,xcolor,tikz}
\usepackage[hmargin=1.06in,vmargin=0.93in]{geometry}
\usepackage{aimr-frontmatter}
\newcommand{\PaperAssuranceStatus}[1]{%
  \par\noindent\textbf{Assurance status.} #1\par\medskip}
\usepackage[colorlinks=true,linkcolor=blue!50!black,urlcolor=blue!50!black,citecolor=blue!50!black]{hyperref}
\ifdefined\pdfgentounicode\input{glyphtounicode}\pdfgentounicode=1\fi
\ifdefined\pdftrailerid
  \pdftrailerid{Robert Barritz, The first degree-four torsion on the five-rung ladder, Version 1, 16 November 2026}
\fi
\hypersetup{pdftitle={The first degree-four torsion on the five-rung ladder},pdfauthor={Robert Barritz}}
\newtheorem{theorem}{Theorem}
\newtheorem{lemma}[theorem]{Lemma}
\newtheorem{splitting}{Lemma}

\newcommand{\Z}{\mathbb Z}
\newcommand{\Q}{\mathbb Q}

\newcommand{\tors}{\operatorname{Tors}}
\newcommand{\im}{\operatorname{im}}
\newcommand{\suppref}[1]{\textnormal{\hyperlink{support}{[Support, #1]}}}
\PaperTitle{The first degree-four torsion on the five-rung ladder}
\PaperAuthors{Robert Barritz}
\PaperPublicVersion{1}
\PaperEditionDate{16 November 2026}
\begin{document}
\PaperTitleBlock

\begin{abstract}
Let \(G=P_5\square K_2\) be the five-rung ladder and let \(F_n(G)\)
be the space of \(n\) ordered distinct points in its geometric realization.
We show that \(H_4(F_n(G);\Z)\) is torsion-free for \(n\leq 11\) and
that its torsion subgroup for \(n=12\) is \((\Z/2)^{924}\), generated
by the previously constructed classes. A reduction of the full integral
boundary isolates the 924 doubling relations and reduces all other possible
torsion to the second homology of an adjacent-column complex on at most
eight labels. We check that boundary over the integers at seven labels
and in every prime characteristic at eight.
\end{abstract}

\PaperAssuranceStatus{Both conclusions are provisional. Separate AI audits
examined the integral reductions, and exact computations checked the
finite boundary ranks. Lean checked the comparison of ordinary cubical
chains with singular homology and the earlier theorem identifying an
injected subgroup of 924 order-two classes. The comparison from the
ordinary chains to the computed matrices, the vanishing through eleven
labels and the exhaustion at twelve use written proofs with exact replays. Those full arguments still need a
mechanical check covering every step or qualified human examination of
the steps outside the mechanical checks before they can be treated as
established. No qualified human mathematician has examined them.}

\section{Introduction}
Use \(F_S(G)=\{x:S\to |G|:x\text{ is injective}\}\), with the subspace
topology, for a finite set of labels \(S\). Write \(F_n(G)\) for
\(S=\{1,\ldots,n\}\). The coefficient group is \(\Z\) unless specified. The empty
configuration is a point.
A sublattice is \emph{primitive} or \emph{saturated} if the quotient by
it is torsion-free.

Chettih and L\"utgehetmann proved torsion-freeness for ordered
configurations on finite trees with loops and conjectured it for all
finite graphs \cite[Conjecture 3]{cl}. Hainaut, Knudsen and Wawrykow
record the conjecture as folklore and study the large-\(n\) homology
over fields \cite[Conjecture 1.7]{hkw}. The predecessor \cite{barritz-v1}
constructs a subgroup \((\Z/2)^{924}\) in degree four on the five-rung
ladder at twelve labels. The question here is when degree-four torsion
first occurs on this ladder and whether the exhibited subgroup exhausts
it at that count. For unordered configurations, Ko and Park
computed the degree-one torsion \cite[Theorem 3.16]{ko-park}.
An, Drummond-Cole and Knudsen asked about torsion of orders
other than two \cite[Question 1.5]{adck}. An's recent
calculations concern unordered configurations on complete
bipartite graphs \cite{an}.

\begin{theorem}\label{thm:main}
Let \(G=P_5\square K_2\).
\begin{enumerate}
\item For \(1\leq n\leq 11\), the group \(H_4(F_n(G);\Z)\) is
torsion-free. In fact the full degree-five boundary in the signed
integral word model has primitive image. The ordinary cubical
boundary has primitive image as well.
\item For \(n=12\), the 924 classes in \cite[Theorem 1]{barritz-v1}
generate all torsion, and
\[
              \tors H_4(F_{12}(G);\Z)\cong(\Z/2)^{924}.
\]
\end{enumerate}
\end{theorem}

The incoming boundary has three types of source. After two integral
eliminations, a single signed map records how the two end columns
contribute. Its kernel first appears at twelve labels because it needs
a six-label end cycle on each side. Each such pair contributes twice a
primitive lower relation. Every other possible torsion class comes from
one of the two adjacent-column complexes, with an end generator on the
unused labels. An end generator takes at least four labels, so the
adjacent calculation needs only seven labels for the first claim and
eight for the second.

The proof uses two saturation arguments. In Sections
\ref{sec:boundary}--\ref{sec:pool}, the signed projection \(\Delta\) on
the full three-column boundary has the same kernel dimension over
\(\Q\) and over every prime field. Its image is therefore primitive,
and its kernel gives the lower relations analyzed in Section
\ref{sec:adj}. In Section \ref{sec:rank}, saturation of the adjacent
boundary \(B_8\) rules out any further torsion at twelve labels.
The rank comparison for \(B_8\) uses localized Young projections for
primes greater than seven, signed character averages at \(3,5,7\),
and four projections detecting the simple modules at \(2\).
The seven-label adjacent calculation uses integral unit pivots.

\section{Cubical chains and local word modules}\label{sec:model}
Suppressing the four bivalent vertices of \(G\) gives three columns
\(L,M,R\), each with two trivalent vertices. At either end there are
two parallel arcs between the retained vertices. Each of the two
interfaces between columns cuts one edge on each rail. Suppression
gives a homeomorphism on the realizations and hence on \(F_n\).

\begin{figure}[ht]
\centering
\begin{tikzpicture}[x=1.16cm,y=0.77cm]
  \draw (0,0)--(4,0) (0,1)--(4,1);
  \foreach \x in {0,1,2,3,4} {\draw (\x,0)--(\x,1);}
  \foreach \x in {0,4} {
    \draw[fill=white] (\x,0) circle (2pt);
    \draw[fill=white] (\x,1) circle (2pt);
  }
  \foreach \x/\a in {1/L,2/M,3/R} {
    \fill (\x,0) circle (2pt);
    \fill (\x,1) circle (2pt);
    \node[below] at (\x,-.13) {\(\a\)};
  }
  \draw[densely dashed,gray] (1.5,-.18)--(1.5,1.18);
  \draw[densely dashed,gray] (2.5,-.18)--(2.5,1.18);
\end{tikzpicture}
\caption{The five-rung ladder. Open dots are suppressed, and the dashed
lines mark the two interfaces.}
\label{fig:ladder}
\end{figure}

Use the integral cubical spine of \cite[\S2]{barritz-v1}. A cube records
ordered stationary words on edges, at most one label sitting at an
inactive vertex, and a moving label and incident half-edge at each active
vertex. Its two faces put a mover at its vertex or insert it into the
edge word. For example if the left mover is \(a\) and the word is
\(bc\), the two left faces have word \(abc\) and an empty vertex, or word
\(bc\) and \(a\) at the vertex. They enter as insertion minus occupancy,
multiplied by the alternating sign of the active coordinate. Orient the
coordinates by column, top before bottom.

The comparison needed here is integral and uses one basis in degree
four for both \(D_4\) and \(D_5\). The occupancy-compatible deformation
retraction and the cellular attaching degrees give this comparison.
In the identified cell coordinates the checked equations are
\(D_4^{\mathrm{word}}=\epsilon_3D_4^{\mathrm{cell}}\) and
\(D_5^{\mathrm{word}}(y)=D_5^{\mathrm{cell}}(\epsilon_5 y)\),
with \(\epsilon_3,\epsilon_5\in\{1,-1\}\).
The first unit rescales the degree-three target and the second
rescales the degree-five source. Both equations use the same
degree-four basis. Cellular homology of the retract
therefore computes the singular homology of \(F_n(G)\)
\cite[Theorem 2.35]{hatcher}. The local geometry, its use at all \(n\),
and the actual signed map comparison are specified in \suppref{G1}.

At each vertex, pair the reference move with the occupied vertex by a
unit boundary. The remaining generators are the empty state and
differences of moves against the reference. At a cut the two rail
words can be split between the columns. Balancing over the free word
algebra on each rail identifies every split of a completed word.
The two opposite-end actions commute. The tensor differential uses
the order \(L,M,R\).

The further local contractions are integral and linear for the seam
actions. The initial contraction keeps the internal count fixed. For
example, at an end it contracts the incidence graph of the two marks
on fixed internal words. Two internal words of length at least two
leave a signed square. The remaining terms decrease internal count,
so the perturbation series terminates in each fixed set of labels.
The inclusions, projections and homotopies preserve the actions that
append seam words. Consequently they induce a chain homotopy
equivalence after balancing. This is the transferred word complex
used below. Appendix~\ref{app:matrix} constructs the contractions and derives the
matrix entries. The earlier derivations, including the
middle square and both end orientations, are recorded in \suppref{G2}.

Write \(X_i=C_{2,i}\), \(K_i=\ker d_{1,i}\), \(U_i=\im d_{2,i}\),
\(Z_i=\ker d_{2,i}\) and \(H_i=K_i/U_i\) for \(i=L,M,R\).
Juxtaposition means the balanced product on the shared interface.
Every identity below is in a multidegree with distinct labels.
The degree-one images are primitive by graph incidence. For degree
two the local two-star cut reduces the image to the two one-sided
incidence maps with their common two-cut quotient. The local
primitivity proof and the explicit word-module identities are in
\cite[\S3]{barritz-v1} and \suppref{G2}. The \(C_{j,i}\) are free over
their interfaces, and the middle chain groups are free bimodules.

\begin{lemma}\label{lem:cut}
Balancing with \(K_i\) or \(Z_i\) is exact in distinct-label degrees
on either interface where it is used below. In these degrees it
takes abelian-free modules to abelian-free modules. The end modules
\(Z_L,Z_R\) admit homogeneous free seam-word bases.
\end{lemma}

\begin{proof}
Fix one cut and work over \(\Z\) or over a field. Use the category
graded by label subsets in which the tensor product on a set \(S\)
sums over disjoint decompositions \(S=S_1\sqcup S_2\).
A free module on a homogeneous basis has one copy of the word
algebra per basis element with its label support reserved.
Equivalently, retain the distinct-label part of the nonnegative
multigrading. All the maps preserve it.

On one rail, the bimodule cut resolution of Appendix~\ref{app:primitivity}
has length one. The two rails give a length-two resolution of
the seam algebra \(E\). It splits on either side. Tensoring on one
side with a module that is free over the coefficient ring in
each label grade gives a free resolution of that module on the
other side of length at most two. Graded free modules are
projective, since one can lift the image of each generator in its
own grade.

By local primitivity, \(\operatorname{coker}d_{1,i}\) and
\(\operatorname{coker}d_{2,i}\) are coefficient-free. On the chosen
interface the complexes with free terms
\(C_{1,i},C_{0,i}\) and \(C_{2,i},C_{1,i}\) exhibit \(K_i\)
and \(Z_i\) as their respective second syzygies. For example,
\[
 \operatorname{Ext}^{1}_E(K_i,N)\cong
 \operatorname{Ext}^{3}_E(\operatorname{coker}d_{1,i},N)=0
\]
for every graded module \(N\) on that side. Thus the syzygies
are projective on the chosen interface. Balancing with such a
syzygy is exact and is a direct summand of balancing with a
free module. It therefore preserves coefficient freeness.
The argument can be applied on either interface of the middle
complex, one at a time.

For an end \(Z_i\), its augmentation quotient by positive-degree
seam words is free over the coefficient ring by the preceding
assertion, using the module supported on the empty set. Lift a
homogeneous basis and map the free seam module on those lifts
onto \(Z_i\). Surjectivity follows by induction on label count.
Projectivity splits this map, so its kernel has zero augmentation
quotient by the choice of lifts. Induction on label count gives
zero kernel.
\end{proof}

\section{Reducing the full incoming boundary}\label{sec:boundary}
The degree-five sources have degrees \(122,212,221\) in the three
columns, where \(122\) means \((1,2,2)\). First project to the three
degree-four targets \(022,202,220\). Each is a local incidence
image with free opposite factors and hence primitive. The kernel
on the source is
\[
   K_L X_M X_R \ \oplus\ X_L K_M X_R \ \oplus\ X_L X_M K_R .
\]
Their remaining outputs lie in the primitive carrier
\[
 P=K_LK_MX_R,\qquad Q=K_LX_MK_R,\qquad T=X_LK_MK_R .
\]
Indeed \(D_4D_5=0\) imposes the two local incidence kernels in each
remaining target. For \(P\) and \(T\) their identification uses
Lemma~\ref{lem:cut}. For \(Q\) it follows by fixing a free middle
square and using ordinary tensor products of end modules.

Next project to \(Q\). On each middle generator the image is the
sum \(U_L\otimes K_R+K_L\otimes U_R\), with intersection
\(U_L\otimes U_R\). The end inclusions are primitive so the sum is
primitive. The two signs in this projection are \(-d_{2,R}\) from
\(122\) and \(+d_{2,L}\) from \(221\). A cancelling common value
lifts to \(222\) by surjectivity of the two end maps onto their
images. Subtract its degree-six boundary. This removes the common
value from both source terms and may change the \(212\) term.
The source of the image with zero \(Q\) component is now
\[
 K_LX_MZ_R\ \oplus\ X_LK_MX_R\ \oplus\ Z_LX_MK_R .
\]

On \(P\) and \(T\), apply the top map to the retained square, on the
right for \(P\) and on the left for \(T\). Their new targets
\(P'=K_LK_MU_R\) and \(T'=U_LK_MK_R\) are abelian-free by
Lemma~\ref{lem:cut}. Only the middle-one source contributes
to this projection. Its boundary has signs \(+d_{2,L}\) and
\(-d_{2,R}\), so the projected image is the image of
\begin{equation}\label{eq:delta}
 V=U_LK_MU_R \xrightarrow{\ \Delta\ } P'\oplus T',
 \qquad v\longmapsto(i_Lv,-i_Rv),
\end{equation}
where \(i_L,i_R\) insert the indicated inclusions \(U_i\subseteq K_i\).

The lower carrier is \(K_LK_MZ_R\oplus Z_LK_MK_R\).
For \(P\), first balance the middle incidence sequence
\(0\to K_M\to C_{1,M}\to C_{0,M}\to\operatorname{coker}d_{1,M}\to0\)
with \(K_L\) on the left. The sequence stays exact by
Lemma~\ref{lem:cut}. Its two middle terms are free on the right
because the middle chain groups are free bimodules and \(K_L\)
has free coefficients. Its final term has free coefficients by
the same lemma. The resulting second syzygy \(K_LK_M\) is therefore
projective on the right by the length-two cut resolution.
Balancing it with \(0\to Z_R\to X_R\to U_R\to0\) gives
\(K_LK_MZ_R\subset P\) with quotient \(P'\).
Reflection identifies the kernel in \(T\). In \(P\), the boundary coming from zero in \(V\) and from
the \(122\) term of the remaining source is
\(U_LK_MZ_R+K_LU_MZ_R\). The first term uses precisely the
kernel of \(X_LK_MX_R\to V\) coming from \(Z_R\), and the
second uses \(X_M\to U_M\) on the \(122\) term.
The reflected argument applies to \(T\). After these images,
the lower quotient is
\begin{equation}\label{eq:lower}
 \mathcal R=(H_LH_M Z_R)\oplus(Z_LH_MH_R).
\end{equation}
A lift of a vector in \(\ker\Delta\) gives a well-defined
additional relation in \(\mathcal R\). Changing the lift changes
its boundary by the images just quotiented out. Write
\(\gamma:\ker\Delta\to\mathcal R\) for this relation map.

The lower quotient \(\mathcal R/\im\gamma\) embeds in
\(C_4/\im D_5\). Each earlier step is obtained by taking a
projection and retaining the kernel modulo its intersection with
the image. The other quotients are free as soon as \(\im\Delta\)
is primitive. This is where a calculation on the full signed
projection is required. The individual local primitivity results
suffice for the other steps. A term-by-term version is in
\suppref{A1}.

\section{When the signed projection acquires a kernel}\label{sec:pool}
Let \(\Lambda=k[t_a:a\in S]\) for \(k=\Z\) or a prime field.
Pooling sends a seam word to the product of its letters, forgetting
their order and rail. The left and right actions on \(H_0(C_M)\)
both give this pooling action. The \(T,B\) moves in
Appendix~\ref{app:transfer} move a cut along its rail. Set one cut
next to a chosen letter and choose any insertion position on the
other rail by moving its cut. The \(E\) move transfers the letter
between these cut positions. These moves can first put all labels
on the bottom rail, then transfer them to the top in any prescribed
order. Finally the two cuts can be placed anywhere. Thus
\(H_0(C_M)\) has one generator on each set of distinct labels.

Let \(E_L,E_R\) be the two interface word algebras over \(k\).
The middle bimodule is a left module over
\(\mathcal S=E_L\otimes_k E_R^{\mathrm{op}}\), and the two end
actions give \(U_L\otimes_k U_R\) the matching right action.
Explicitly, \((a\otimes b^{\mathrm{op}})m=amb\) and
\((u\otimes v)(a\otimes b^{\mathrm{op}})=ua\otimes bv\).
Local primitivity lets the kernels and images commute with scalar
extension. Write \(\iota_M:V\to U_L C_{1,M}U_R\) for the map
induced by \(K_M\hookrightarrow C_{1,M}\). The two free middle
incidence sequences identify its kernel by dimension shifting:
\[
   \ker\iota_M \cong
   \operatorname{Tor}^{\mathcal S}_2
   (U_L\otimes_k U_R,H_0(C_M)).
\]
For \(P'\) and \(T'\), the corresponding second Tor vanishes. In
each case the \(K_i\) factor is cut-exact, and the other end \(U_j\)
has the length-one free resolution \(0\to Z_j\to X_j\to U_j\to0\).
Their exterior tensor product gives a length-one projective
resolution over \(\mathcal S\): the tensor of two one-sided
projectives on different cuts is a summand of the tensor of
two free modules, and the coefficient groups are free.
Thus both retained targets inject into the versions with middle
degree one. After this inclusion the signed projection factors as
\[
 V\xrightarrow{\ \iota_M\ }U_L C_{1,M}U_R
  \xrightarrow{\ (i_L^{(1)},-i_R^{(1)})\ }
 K_L C_{1,M}U_R\ \oplus\ U_L C_{1,M}K_R .
\]
In free middle degree one the two maps \(i_L^{(1)},i_R^{(1)}\)
are ordinary tensor inclusions on each label allocation. The
composite therefore has kernel \(\ker\iota_M=\ker\Delta\) over
each coefficient ring \(k\).

After pooling the two end resolutions, denote the maps by
\(\bar J_i:\bar Z_i\to\bar X_i\) and put
\(\mathcal K_i=\ker\bar J_i\). The pooled modules \(\bar Z_i\) and
\(\bar X_i\) are free over \(\Lambda\) in distinct-label degrees.
The top homology of their tensor product computes the second Tor
above. Taking the right kernel first is valid because the left
factors are free. In particular
\begin{equation}\label{eq:pooled}
 \ker\Delta\cong
 \ker\bigl(\bar J_L\otimes 1:
 \bar Z_L\otimes_{\Lambda}\mathcal K_R
 \longrightarrow \bar X_L\otimes_{\Lambda}\mathcal K_R\bigr).
\end{equation}
The two cut-position sequences and the length-two tensor
calculation are detailed in \suppref{A1--A2}.

Here are the finite end checks. The first two rank columns refer
to \(d_2\) and the joint map \((d_2,p)\) on \(X_i\), where \(p\)
pools the square's exterior seam words. The last column records
the rank on unparked coordinates of the end kernel.
The ranks of \(\bar Z_i\) are derived from the free generators
on supports of size four, five and six. Their numbers on a
fixed support are \(6,140,1850\), including the six-label
detector in the last entry. Counting the padded generators
on a fixed five-set gives \(5\cdot6+140\), and on a fixed
six-set gives \(\binom64\cdot6+6\cdot140+1850\).
\begin{center}
\small
\begin{tabular}{crrrr}
\toprule
Labels & \(\operatorname{rank}d_2\) &
  Joint rank & \(\operatorname{rank}\bar Z_i\) & Leading rank\\
\midrule
4 & 18 & 24 & 6 & 6\\
5 & 280 & 450 & 170 & 140\\
6 & 3,130 & 5,909 & 2,780 & 1,849\\
\bottomrule
\end{tabular}
\end{center}
Below four labels the end cycle domain is zero. The joint
eliminations use unit pivots. Primitivity of the joint image
gives primitivity after restricting to \(Z_i\). If \(m(0,y)\)
has a preimage under \((d_2,p)\) for \(m\ne0\), then \((0,y)\)
also has a preimage, necessarily in \(Z_i\). The ranks of
\(\bar J_i\) are thus \(6,170,2779\), and the pooled kernel has
ranks \(0,0,1\) on four, five and six labels in every
characteristic.

For five labels the rank-60 lower-count part of \(Z_i\) consists
of the four-label cycles padded by the fifth letter on either
rail. At six labels the lower-count rank is 2,221. The 2,220
padded basis elements and the literal six-label cycle \(z_i\)
give a basis of this part. The latter has zero pooled value,
and the independent padding replay verifies its unit extension.
The leading ranks in the table give the remaining basis elements.
In particular the end bases may include \(z_i\) as a homogeneous
six-label generator. The full small replays and the fixture are in
\suppref{A2}.

\begin{splitting}\label{lem:pooled-split}
The restriction of \(\bar J_i\) to the ordinary free generators
on supports of sizes four through six has a
\(\Lambda\)-linear left inverse in distinct-label degrees.
The additional chosen generator \(z_i\) on each six-set
has zero image.
\end{splitting}

\begin{proof}
In \(\bar X_i\) a basis coordinate is an end square \([x,y]\)
with a monomial in the complementary labels. Its internal
support is the set of letters of \(x,y\). For a fixed set \(S\)
let \(\pi_S\) retain the coordinates of internal support \(S\),
including their monomial multiples. In grade \(S\) these are
the unparked rows, with empty seam words before pooling.
Multiplication by a disjoint monomial preserves the internal
support, so \(\pi_S\) is \(\Lambda\)-linear.

Let \(G_S\) be the free coefficient span of the ordinary end
basis generators on \(S\). The unparked projection of \(Z_i\)
on \(S\) has primitive image of rank \(6,140,1849\) at
\(|S|=4,5,6\), respectively. The replay obtains a kernel
basis by reducing the boundary columns with unit pivots.
It carries the unparked square coordinates along each source
operation and reduces the resulting leading columns with unit
pivots as well. Its kernel on the unparked projection consists
of the padded generators and, at six, the extra detector, as
in the preceding basis calculation. Choose \(G_S\) by lifting
a basis of the primitive unparked image. Then the diagonal
block \(\pi_S\bar J_i|_{G_S}\) has an integral left inverse.
Extend it to the monomial multiples.

Homogeneity gives
\(\pi_{S'}\bar J_i|_{\Lambda G_S}=0\) if \(S'\not\subseteq S\).
For \(r=4,5,6\), let \(L_r\) be the sum of the just-constructed
row readouts for the \(r\)-sets. Let \(J_r\) be the restriction
of \(\bar J_i\) to their free generator summands. Thus
\(L_rJ_r=1\) and \(L_rJ_s=0\) for \(s<r\).
Given a vector \(y\), set \(y_6=y\), take \(b_r=L_r y_r\) in
descending order, and put \(y_{r-1}=y_r-J_r b_r\).
On the image of the ordinary short generators this returns
their original coefficients \((b_4,b_5,b_6)\).
Each step is \(\Lambda\)-linear and defined over \(\Z\).
The left-inverse identity therefore persists over prime fields
and after tensoring with the other pooled kernel. The remaining
chosen generator \(z_i\) has zero image by the detector check
in \suppref{A2}.
\end{proof}

Since \(\mathcal K_R\) starts at size six, for \(n\leq11\) only
ordinary short generators of \(\bar Z_L\) can occur in
\eqref{eq:pooled}. Thus \(\ker\Delta=0\). At \(n=12\) the
remaining possibilities are the products of \(z_L\) and \(z_R\)
on complementary six-sets. There is one basis element for each
choice of the left six-set, hence 924. Both conclusions hold
over \(\Z\) and every prime field. The target of \(\Delta\) is
free. The kernel embeds in the free top term of the pooled
resolution and the image embeds in the free target. The
resulting extension of the image by the kernel splits, so
the source \(V\) is also free. Base change and the kernel
dimensions give equality of the rational rank and the rank
modulo every prime. By the Smith normal
form, \(\im\Delta\) is primitive.

\section{The adjacent quotient and the twelve-label corrections}\label{sec:adj}
Let \(A_j=H_2(C_*(LM;j);\Z)\), where \(C_*(LM;j)\) is the
adjacent-column word complex on a fixed \(j\)-set, retaining the
two exterior seam words. Reflection gives the same group from
\(MR\). Its degree-two quotient by the incoming boundary has a
primitive subgroup \(H_LH_M\). To see this, first eliminate the
two pure projections by the local incidence splittings. The
remaining primitive carrier is \(K_LK_M\) and the residual image
is \(U_LK_M+K_LU_M\). The quotient by \(H_LH_M\) in the full
degree-two chain quotient is free. Also, the quotient of that
chain quotient by \(A_j\) is an image in degree one and is free.
Thus \(H_LH_M\), \(A_j\) and the degree-two chain quotient all
have the same torsion.

In \eqref{eq:lower} choose the homogeneous free basis for the
exterior \(Z\). For an exterior generator \(g\) with homogeneous label support
\(S_g\), the adjacent factor uses the complementary labels
\(S\setminus S_g\).
The support includes every label in that basis element.
In the literal six-label generator all 1,534 terms use its
six labels. Its terms have internal counts four (690 terms)
or five (844 terms) with the other labels on the seams.
The balanced product identifies the seam-word copies contributed
by the free exterior module with the seam words of the adjacent
factor. Hence the sum indexed by the exterior basis is a direct
sum over homogeneous supports and generators. Each \(S_g\) has
at least four labels. At most seven adjacent labels occur for
\(n\leq11\). At \(n=12\) an eight-label adjacent factor occurs
exactly when \(|S_g|=4\). There are six such exterior generators
on every four-set and two orientations. This accounts for
\begin{equation}\label{eq:copies}
             2\binom{12}{4}\cdot6=5{,}940
\end{equation}
copies of the eight-label quotient. The argument includes parked
seam labels through the balanced product.

It remains to place the image of \(\gamma\) at twelve labels.
For a complementary six-plus-six allocation write
\(z_L=\sum_i x_i a_i\) and \(z_R=\sum_j b_j y_j\) in the free
end-square bases. The seam coefficients \(a_i,b_j\) have zero
pooled value. If \(m_0\) is the empty middle state, choose middle
one-chains with \(d_Mh_i=a_i m_0\) and \(d_Mk_j=m_0b_j\).
These exist by the incidence calculation of \(H_0(C_M)\).
For the double connecting map use the resolution
\((Z_L\to X_L)\otimes_k(Z_R\to X_R)\), where each arrow
is the inclusion and each \(Z_i\) has resolution degree one.
Write \(\partial\) for this resolution differential. Represent the
top pooled generator by \(z_Lm_0z_R\) with middle degree zero.
The signed \(\partial\) of this representative lifts in middle
degree one to
\(\sum_i x_i h_i z_R-\sum_j z_L k_j y_j\).
Applying \(\partial\) again to that new lift gives
\[
       Y=\sum_{i,j}x_i(h_i b_j-a_i k_j)y_j.
\]
Its middle differential vanishes, so \(Y\) lies in the degree-five
source \(X_LK_MX_R\). The connecting maps for \(C_{0,M}\to
H_0(C_M)\) and \(C_{1,M}\to\im d_{1,M}\) send the pooled class
to the image of \(Y\) in \(V\). This gives the integral normalization
of the chosen basis element in \eqref{eq:pooled}. The
degree-five boundary of \(Y\) has components \(p_Lz_R\) and
\(z_Lp_R\) with
\[
           p_L=\sum_i (d_Lx_i)h_i,\qquad
           p_R=\sum_j k_j(d_Ry_j).
\]
The remaining terms cancel by \(d_Lz_L=d_Rz_R=0\).
In the left adjacent quotient \(p_L\) is the negative of
\(z_Lm_0\), using the boundary of \(\sum_i x_i h_i\).
Reflection gives the right statement with the induced tensor sign.

The six-label integral reduction gives the residual coordinates
of \(z_Lm_0\) with gcd exactly two. It also checks an integral
preimage for the difference from that residual. Primitivity
of the mixed embedding above gives a half of \(p_L\) that
is primitive in \(H_LH_M\), and the same holds on the right.
Thus the relation in \(\mathcal R\) is twice a primitive vector.
Its two components belong to the summands with exterior
generators \(z_R\) and \(z_L\) on the chosen six-sets. A different
allocation uses a different generator support in each orientation.
Consequently these 924 pairs of summands are disjoint, and they
are separate from every four-label exterior summand in
\eqref{eq:copies}. This signed lift and its six-label detector
are checked in the predecessor \cite{barritz-v1} and traced in
\suppref{A1--A2}.

The boundary calculation in Section~\ref{sec:rank} proves
that all \(A_j\) for \(j\leq8\) are torsion-free. For \(n\leq11\)
there are no lower corrections, and \(\mathcal R\) is free.
The successive free quotients of Section~\ref{sec:boundary}
then make \(C_4/\im D_5\) free. For \(n=12\), the preceding
calculation gives the more precise reduction
\begin{equation}\label{eq:mainred}
 \tors(C_4/\im D_5)
  \ \cong\ 
  (\Z/2)^{924}\oplus(\tors A_8)^{\oplus5940}.
\end{equation}
The first summand is the contribution of the disjoint
six-plus-six pairs. Every other possible torsion comes from
\eqref{eq:copies}, and the upper quotients are free. Thus
\(A_8\) being torsion-free is sufficient to exhaust the torsion.

In the integral transferred model one has
\(0\to H_4\to C_4/\im D_5\to\im D_4\to0\).
The last group is free as a subgroup of \(C_3\), so the two
groups on the left have the same torsion. The same exact
sequence applies to ordinary cubical chains because their
degree-three group is free. By the signed
comparison this is integral singular homology. The subgroup
from the 924 published classes has the order of the full
torsion subgroup in \eqref{eq:mainred} once \(\tors A_8=0\).
It therefore equals the full torsion subgroup, independently
of the choice of bases for the lower quotient. This proves
Theorem~\ref{thm:main} subject to the following boundary checks.

\section{The adjacent boundary in every characteristic}\label{sec:rank}
Write \(B_j\) for the incoming degree-three boundary of the
adjacent complex on \(j\) labels. Its sources are an end square
times a middle one-chain and an end one-chain times a middle
square. Choose the local type, ordered mover slots, internal
word lengths and the four seam cuts. Filling these slots in
canonical order determines a shape. Every permutation of the
labels gives one distinct labelled source of that shape.
The signed formulas insert the chosen mover at the appropriate
end of its word, using the induced product sign. Independent
enumeration and a raw-face evaluator check the signed source
census against these formulas. The precise encodings and
tests are in \suppref{B1--B2}.

\subsection{Integral elimination through seven labels}
The source is empty below three labels. The nonempty ranges
through seven have the following complete integral replays.
\begin{center}
\small
\begin{tabular}{rrr}
\toprule
Labels & Source columns & Unit pivots\\
\midrule
3 & 12 & 12\\
4 & 264 & 264\\
5 & 4,560 & 4,530\\
6 & 74,160 & 71,520\\
7 & 1,199,520 & 1,097,109\\
\bottomrule
\end{tabular}
\end{center}
In each replay the algorithm subtracts earlier pivot columns
to reduce a source. A nonzero reduced column has a unit
leading entry and becomes a pivot. Distinct pivot rows give
a triangular minor with unit diagonal. Reduction accounts
for all columns in the integral span of these pivots. This
proves integral primitivity.
At seven labels there are 238 shapes, each with \(7!\)
labellings. The two complete traversals have different
source orders and share the signed generator. A separate
enumeration matches its signed column fingerprint
\suppref{B1}. The table proves freeness of \(A_j\) for
\(j\leq7\).

\subsection{The eight-label matrix and primes greater than seven}
On eight labels there are 490 shapes and 19,756,800 labelled
columns. The four source families have 168, 126, 126 and
70 shapes. The \(S_8\)-action by relabelling is free on each
shape orbit, so the chain groups are sums of regular
label modules. A coefficient \(\pm\sigma\) in the resulting
group-algebra matrix is a unit. It eliminates one whole
source and target orbit by equivariant integer operations.
The 383 verified orbit pivots account for \(383\cdot8!
=15{,}442{,}560\) ordinary unit directions. The resulting
107 source shapes include 18 zero columns. The trimmed
residual \(B\) has 89 source and 256 target shapes, and the
localized replay may retain the zero columns. Both the signed
census and the orbit elimination are replayed in \suppref{B2}.

For every partition \(\lambda\) of eight, the Young
symmetrizer \(y_\lambda\) satisfies
\(y_\lambda^2=h_\lambda y_\lambda\), where \(h_\lambda\)
is the product of the hook lengths \cite[Theorem 5.11.3, p.\ 391]{grinberg}. Each
\(h_\lambda\) is a unit in \(\Z[1/210]\).
Over characteristic zero and every characteristic greater
than seven, the Specht modules give the split simple
components. The idempotent \(y_\lambda/h_\lambda\) selects
one multiplicity row. If the projected rank is \(r_\lambda\)
and the Specht dimension is \(d_\lambda\), the contribution
to the full rank is \(d_\lambda r_\lambda\).

The computation selects translates of \(y_\lambda\) with
a unit coordinate minor to express the projected matrices.
It then uses only pivot entries and column-content divisions
whose prime factors lie in \(\{2,3,5,7\}\). For example a
pivot \(a\) in column \(q\) removes entry \(b\) from another
column \(c\) by replacing \(c\) by \(ac-bq\), an invertible
operation over the indicated localization. Clearing the pivot
column separates that unit direction. The trivial component
is zero integrally. All 21 nontrivial components have zero
residual after their localized eliminations. Thus their
ranks agree over \(\Q\) and every prime field of
characteristic greater than seven. Their weighted sum is
1,465,177, and restoring the orbit pivots gives
\begin{equation}\label{eq:rank}
       \operatorname{rank}_{\Q} B_8
       =15{,}442{,}560+1{,}465{,}177=16{,}907{,}737 .
\end{equation}
The localized operations, hashes and expected weighted
rank are in \suppref{B3}.

\subsection{The primes three, five and seven}\label{sec:odd}
Let \(W\) be the order-128 group preserving the complete
binary tree on eight leaf labels. A permutation in \(W\)
has three parity bits for its child interchanges.
Bit zero counts the leaf swaps, bit one the swaps in the
four-leaf halves, and bit two the interchange of the halves. A mask \(i\)
specifies the sign character obtained by combining the
selected parity bits. Let \(s_i\) be its signed cycle-type
row divided by \(|W|\). Within the subgroup preserving
both four-leaf halves, the two halves have their own
two-bit masks. In each half, bit zero counts its two leaf
swaps and bit one its middle swap. Use \(t_{a,b}\) for the
normalized signed cycle-type row of the sign with masks
\(a\) on the first half and \(b\) on the second.
A cycle-type coordinate is the number of contributing
group elements counted with their character signs divided
by the subgroup order.

Let \(M=\im(B\bmod p)\) for an odd prime \(p\), and let
\(\varphi_M(t)\) be its Brauer character on the cycle type \(t\).
Here this means the sum of the characteristic-zero lifts of
the eigenvalues, which have power-of-two order on \(W\).
The lifted traces depend only on \(S_8\)-cycle type. If \(e_i\)
is the sign idempotent giving \(s_i\), then
\[
  \dim_{\mathbb F_p}(\bar e_iM)=\sum_t s_i(t)\varphi_M(t),
  \qquad \sum_t\delta_1(t)\varphi_M(t)=\varphi_M(1)=\dim M .
\]
The same formula uses \(t_{a,b}\) for a half-subgroup projector.
For the pairing, restrict \(M\) to \(W\). Maschke's theorem
expresses it as the image of an idempotent on a free
\(\mathbb F_p[W]\)-module. Lift the idempotent to an endomorphism
over \(\mathbb Z_p[W]\). Starting with any lift \(x\), iteration
of \(x\mapsto 3x^2-2x^3\) squares the \(p\)-adic error ideal
of \(x^2-x\) at each step. Its limit is idempotent, and its
image is a free \(\mathbb Z_p\)-lattice lifting \(M\).
In an unramified extension containing the required roots
of unity, each eigenvalue projector of a group element
is integral because the element's order is prime to \(p\).
Its rank survives reduction, as does the rank of the sign
average. The ordinary trace of that average on the lift
therefore gives the displayed Brauer pairing. This argument
also applies to the half-subgroup. The cycle-type identity
and the rank inputs are checked in \suppref{B4}.

Independent enumeration gives the following identity of
cycle-type rows, where \(\delta_1\) is one at the identity
and zero at the other types:
\begin{equation}\label{eq:trace}
 \delta_1=s_0+s_1+11(s_2+s_3)+7(s_4+s_5)-3(s_6+s_7)
            +24(t_{0,3}+t_{1,2}).
\end{equation}
Thus ten projected ranks suffice for the identity trace,
which is the entire rank of \(B\). Their exact rational
ranks, calculated from the ordinary Specht traces, are
\[
\begin{array}{c|rrrr}
 &s_0&s_1&s_2&s_3\\ \hline
 \operatorname{rank}&10481&12343&10527&12355\\[2pt]
 &s_4&s_5&s_6&s_7\\ \hline
 \operatorname{rank}&10481&12342&10527&12355
\end{array}
\qquad
\begin{array}{c|rr}
 &t_{0,3}&t_{1,2}\\ \hline
 \operatorname{rank}&22902&22912 .
\end{array}
\]
All ten match under full traversal at each of 3, 5 and 7.
The audit independently generates the signs and verifies
every entry of those projected matrices against the signed
residual. Its 336,420 columns per prime and the exact
cycle-row identity give the rank in \eqref{eq:rank}
in all three fields \suppref{B4}.

\subsection{Characteristic two}
Let \(F\) be the target lattice of \(B\) over
\(\Z_{(2)}\), let \(L_B=\im B\), and put
\(L_B^{\rm sat}=F\cap(L_B\otimes\Q)\). The reduction
of \(L_B^{\rm sat}\) modulo two injects into \(F/2F\),
since the saturation is primitive. The defect
\[
       D=\bigl(L_B^{\rm sat}/2L_B^{\rm sat}\bigr)/
                         \im(B\bmod2)
\]
is an \(\mathbb F_2[S_8]\)-module. Its dimension is the
drop in rank. For an idempotent \(e\) over \(\Z_{(2)}[S_8]\),
passing to its image preserves exact sequences, even
if \(e\) is noncentral. Surjectivity follows by applying
\(e\) to a preimage. Its image in a free lattice is a
direct summand, so its rank commutes with reduction. Therefore
\begin{equation}\label{eq:defect}
  \dim_{\mathbb F_2}\bar eD
   =\operatorname{rank}_{\Q}(eB)
     -\operatorname{rank}_{\mathbb F_2}(\bar e B).
\end{equation}
If a family of idempotents acts nontrivially on every
simple module, zero defects for that family force \(D=0\).
Indeed the projected dimensions are additive along a
composition series.

Use the averages for \(C_{15}=\langle(123)(45678)\rangle\)
and \(C_3\times C_3=\langle(123),(456)\rangle\).
Use also \(y/45\), the Young idempotent from the
\(S_6\) tableau with rows \(123,45,6\).
The fourth projector is the average for the subgroup
\(J\) of order 21 fixing label 8 and acting on the first
seven labels as \(x\mapsto ax+b\) on \(\Z/7\), where
\(a\in\{1,2,4\}\). The denominators of all four projectors
are units over \(\Z_{(2)}\).

The six simple modules are indexed by the six partitions
of eight with distinct parts \cite[\S\S10--11, pp.\ 36--41]{james}.
The simple labelled \(\lambda\) is the quotient of its
Specht module by the radical of the tabloid form.
If \(s_i\) is a Specht basis, the projected simple dimension
is the rank of \((\langle s_i,\bar e s_j\rangle)_{ij}\)
over \(\mathbb F_2\). This follows because pairing with
all \(s_i\) has kernel precisely the radical. Two exact
constructions of these small matrices, one by orbit span
and one by standard polytabloids, give the following
dimensions \suppref{B5}.
\begin{center}
\small
\begin{tabular}{lrrrrr}
\toprule
Partition & Simple dimension & \(C_{15}\) & \(C_3\times C_3\) &
  \(y/45\) & \(J\)\\
\midrule
\(8\) & 1 & 1 & 1 & 0 & 1\\
\(7,1\) & 6 & 0 & 2 & 0 & 0\\
\(6,2\) & 14 & 2 & 2 & 0 & 0\\
\(5,3\) & 8 & 0 & 0 & 0 & 2\\
\(5,2,1\) & 64 & 4 & 8 & 1 & 2\\
\(4,3,1\) & 40 & 0 & 0 & 2 & 0\\
\bottomrule
\end{tabular}
\end{center}
The first three projectors leave only the \(8\)-dimensional
simple \(D^{(5,3)}\) undetected. Averaging over \(J\) gives
a two-dimensional image on that simple.

The rational comparison ranks are the traces of the
projectors on the rational image of \(B\), calculated
using its Specht multiplicities. For example \(J\)
contains six elements of type \((7,1)\), fourteen of
type \((3,3,1,1)\) and the identity. For \(y/45\) the
trace is the signed sum over its row and column
permutations divided by 45. The resulting rational and
binary ranks both give \(97{,}331,\ 161{,}637,\ 32{,}848,\
69{,}759\), in the projector order above.
For \(C_3\times C_3\) the binary replay gives
68,517 pivots after supplementary equivariant
cancellations. Restoring the fixed dimensions of 105
regular \(S_7\) directions and 429 regular \(S_6\)
directions adds \(105\cdot560+429\cdot80=93{,}120\).
The supplementary cancellations use group-algebra unit
operations after restriction first to \(S_7\), then to \(S_6\).
The order-nine subgroup \(C_3\times C_3\) lies in both, so
these operations commute with its averaging projector. The
cancelled identity blocks contribute their fixed dimensions.
The subgroup acts freely by left multiplication
on each regular basis, giving one fixed direction per orbit,
\(7!/9=560\) or \(6!/9=80\).
Its rational comparison comes directly from the Specht
traces. The order-21 comparison regenerates and verifies
all 170,880 columns of the orbit-sum matrix and replays
their elimination in characteristic two. See \suppref{B5}
for the four comparisons and the independent checks.
Equation \eqref{eq:defect} and the table show \(D=0\).

Together the prime checks show that the rank of \(B_8\)
over every prime field equals its rational rank. In the
Smith normal form a nonzero invariant factor divisible
by \(p\) would lower the rank modulo \(p\). Every nonzero
factor is therefore a unit. Thus \(A_8\) is torsion-free,
completing the boundary checks and Theorem~\ref{thm:main}.

\section{Scope, further extensions, and assurance}\label{sec:assurance}
The statements are for degree four on this fixed
ordered configuration space. The eight-label adjacent
test is used because the smallest exterior kernel
generators have four labels. The method at larger label
counts would require additional adjacent and pooled
calculations.

\paragraph{Assurance.}
The two claims are provisional under the author's
\emph{AI Assisted Mathematical Research Public Release Standard}
(AIM-R v2.6, editorial edition 2) \cite{aimr,readability}.
The sequel uses written reductions and exact integer and finite-field
rank computations in Node.js, Python and .NET.
Lean verifies the signed ordinary cubical comparison and the earlier
924-class subgroup theorem. Appendix~\ref{app:matrix} gives the written
comparison to the computed matrices. See \suppref{A0} for the scope
of the checks.

\paragraph{Research and review roles.}
Robert Barritz directed the research. OpenAI Codex assisted with
proofs, software, formalization and drafting. Fresh-context Codex
audits of the private drafts checked representative arguments and
replays. Claude (Anthropic) and ChatGPT (OpenAI) provided adversarial reviews of the
preceding Version 1 candidate. ChatGPT received the paper and support
in a blind review. Claude also reviewed the model-to-matrix comparison,
the cut argument and the signed lift in Revision 3. The support
records each review's scope and the checks of this revision.

\paragraph{Support and corrections.}\hypertarget{support}{}
The accompanying \nolinkurl{Five_Rung_Sequel_Support_V1.zip}
contains the source and frozen replays.

The verification report is at
\mbox{\nolinkurl{report/VERIFICATION_AND_REPRODUCIBILITY.md}}.
Its \texttt{README.md} maps the support labels used above
to the precise files. It also gives a short verification
command and the prerequisites for the full replays.
The bundled files retain their rights notices.
For a correction, give the edition and affected statement at
\href{https://tally.so/r/XxVr7O}{https://tally.so/r/XxVr7O}.
The author is responsible for corrections and will link any
substantive correction to its affected released edition.

\appendix
\section{From cubical chains to the matrices}\label{app:matrix}

\subsection{Word coordinates and reference moves}\label{app:words}
Use the cubical coordinates of Section~\ref{sec:model}. A mover is
specified by its vertex, half-edge and label. Stationary labels are
ordered on each edge, and there may be one occupant at any inactive
vertex. All labels in a state are different. The two moves at opposite
ends of a single edge are allowed when their labels differ.
Use the vertex order \(L_T,L_B,M_T,M_B,R_T,R_B\). Removing an active
coordinate has sign \((-1)^a\), where \(a\) is the number of active
vertices before it. The two faces, in that order of coefficients, are
insertion at the chosen end of the word and occupancy of the vertex.

Orient the internal words from top to bottom. On an interface read
each completed rail word from left to right. With that orientation, the
two actions on a cut word concatenate its two parts, and a balancing
relation moves a cut past one letter. If a half-word is stored outward
from the vertex on the right, reverse it when forming the completed
word. Distinct splits of that completed word form a path, so their
quotient is free on the completed word. This gives the chain
identification between the balanced local product and ordinary signed
word chains. Insertions at opposite ends of an edge commute on
disjoint labels. In the cut pieces all seam actions are at the ends
away from the retained vertices.

At each retained vertex choose its incident seam as reference at an
end column, and its left seam in the middle column. Replace an
occupant \(a\) by occupancy of \(a\) minus insertion of \(a\) into the
reference edge with the vertex empty. Pair this new generator with the
reference move. Its boundary there is a signed unit. Replace each
other move by its difference from the reference move on the same
label. The remaining local basis has the empty vertex and those
differences. For each reference pair the elementary homotopy sends
the new occupant to the negative reference move, with the sign of its
position among the active coordinates. The other faces commute with
the insertion operation and anticommute with this homotopy with the
tensor signs. Thus the reference cancellation is a chain contraction.
It preserves labels and commutes with all seam padding. In particular
each remaining move has boundary chosen insertion minus reference
insertion. These are the chains on which the following transfer acts.

\subsection{Local contractions and differentials}\label{app:transfer}
The internal count includes movers and stationary labels on internal
edges. Write the differential after reference reduction as
\(d_0+\delta\). Here \(d_0\) inserts into internal edges and \(\delta\)
inserts onto seams, with the signs above. The former preserves
internal count. Each term of the latter reduces it by one. In the
following incidence complexes the empty mark state is in degree zero,
marks are in degree one, and a pair of marks is in degree two.

\paragraph{An end column.}
The two internal arcs are indexed \(0,1\). Fix their completed
words \(x,y\), putting each mover at the corresponding word end.
A nonempty arc \(j\) has top mark \(U_j\) and bottom mark \(V_j\).
A double mark \(C_{uv}\) is allowed precisely when the first
letter of arc \(u\) differs from the last letter of arc \(v\).
The internal boundary sends a mark to the empty mark state and
sends \(C_{uv}\) to \(V_v-U_u\). The seam boundary of \(C_{uv}\)
moves the top letter to the near end of the top seam with sign
minus, leaving the bottom mark. Moving the bottom letter has
sign plus and leaves the top mark. For a single mark the seam
boundary has sign minus. In both cases remove the emitted letter
from the completed internal word. End seam words in these local
formulas are read outward.

Choose a breadth-first forest with vertices visited in the order
\(U_0,U_1,V_0,V_1\), and with neighbours in the displayed arc order.
For a nonempty graph write \(U\) for the first root. Send the empty
mark state to \(U\) by \(h\), and send a mark to its oriented forest
path from its own root. On degree one project a mark to its root
minus \(U\), and on degree two project an edge to the edge minus the
forest path between its ends. Take coefficients in the reduced
generators listed below. The inclusion \(i\) inserts these generators
as their displayed cycles, and \(h\) is zero on double marks.
For an empty graph keep the degree-zero state. The path identities
give \(d_0h+hd_0=1-ip\), where \(p\) denotes the projection. They also
give \(pi=1,\ h^2=0,\ hi=0,\ ph=0\).

The retained generators with empty seams are:
\[
\begin{array}{c|l}
\text{degree}&\text{generator and internal words}\\ \hline
0&\text{empty state, } x=y=\varnothing\\
1&\eta_j(a)=U_j-V_j,\ \text{one letter }a\text{ on arc }j\\
1&\rho_{a,b}=U_0-U_1,\ (x,y)=(a,b)\\
2&z(x,y)=C_{00}-C_{01}-C_{10}+C_{11},\ |x|,|y|\geq 2 .
\end{array}
\]
If one arc is empty there is at most one edge, with two components
only for a singleton. When both arcs are nonempty, remove from
\(K_{2,2}\) exactly the diagonal edge for each singleton arc. The
only disconnected such graph occurs with two singleton arcs, giving
\(\rho\). A cycle exists exactly when both arcs have length at least
two. This proves the four-label lower bound for \(X_L,X_R\) and hence
for their kernel bases. The four-label square count is \(4!=24\)
on a fixed four-set. The checked rank 18 gives the six generators
used in \eqref{eq:copies}.

\paragraph{The middle column.}
At each vertex write \(s\) for right seam minus left seam and \(r\)
for rung minus left seam. Fix the \(s\)-moves and their labels, and
the completed rung word. On the remaining vertices apply the same
augmented-mark contraction to the \(r\)-marks of the rung, taking the
top mark first when present. If a fixed \(s\)-move precedes an
\(r\)-move, use its tensor sign on \(d_0\) and on the inverse unit
or path in \(h\). With both \(s\)-moves the block has just one
degree-two state for every stationary rung word \(w\). With one
\(s\)-move only the empty rung survives. With no \(s\)-move, an empty
rung gives the degree-zero generator, and a singleton rung label
\(c\) gives \(r_T(c)-r_B(c)\). Longer completed rung words give a
single edge joining the two marks, so those blocks are acyclic.
The degree-one generators used in the matrix are \(T_a=s_T(a)\),
\(B_b=s_B(b)\) and \(E_c=r_T(c)-r_B(c)\). The degree-two generator is
\(W(a,b,w)=s_T(a)s_B(b)\) with stationary rung word \(w\).

For a rail \(j\), write its two seam words as \((l_j,r_j)\), both
read left to right. Define the operation \(\mathcal D_j(a,u)\) on a
basis state to replace those words by the difference
\[
       (l_j u, a r_j) - (l_j a u,r_j).
\]
The letters \(a,u\) in this expression are removed from their mover
or rung positions. Let \(\mathcal I_j(c)\) insert \(c\) at the right
end of \(l_j\). Degree-one boundaries are
\[
 d_1T_a=\mathcal D_T(a,\varnothing),\qquad
 d_1B_b=\mathcal D_B(b,\varnothing),\qquad
 d_1E_c=\mathcal I_B(c)-\mathcal I_T(c),
\]
each applied to the empty middle state with the given seam words.
For a rung word \(w\), empty words allowed, the degree-two boundary is
\begin{align}\label{eq:middle-explicit}
 d_2 W(a,b,w)={}&\mathcal D_T(a,w)B_b
             -\mathcal D_B(b,\operatorname{rev}w)T_a\\
 &+\sum_{w=u c v}
   \mathcal D_T(a,u)\mathcal D_B(b,\operatorname{rev}v)E_c .\notag
\end{align}
The sum has one term for each letter \(c\), with its prefix \(u\)
and suffix \(v\).

\paragraph{Transfer rule and signs.}
For each local block let \(i,p,h\) be the inclusion, projection and
homotopy just specified. On a reduced generator set
\[
 I=(1+h\delta)^{-1}i,\qquad d_{\mathrm{red}}=p\delta I.
\]
The other two perturbed maps are \(P=p(1+\delta h)^{-1}\) and
\(H=(1+h\delta)^{-1}h\). These are finite sums in each label grade:
every \(\delta\) drops internal count and \(h\) preserves it.
The perturbation lemma \cite[Basic Perturbation Lemma]{crainic}
gives \(PI=1\), \(dH+Hd=1-IP\) and the signed chain maps
\(I,P\). The sign here corresponds to \(d_0h+hd_0=1-ip\).
This is also an algorithm for all end boundaries. For example
\(d_1\eta_j(a)\) is bottom insertion minus top insertion. The
boundary of \(\rho_{a,b}\) is top-seam prefix \(ab\) minus prefix
\(ba\), obtained by one further \(-h\delta\) step.

For the middle formula, the successive terms are obtained by emitting
one mover to a seam and, if a lift is needed, marking the nearest
available letter of the rung. If \(s_B(b)\) survives, every rung
letter is emitted at the top in order, giving \(\mathcal D_T(a,w)\).
If \(s_T(a)\) survives, the bottom emissions are in reverse order
and the coordinate sign is minus. To leave \(E_c\), the bottom
emits the suffix until its \(r\)-mark selects \(c\), and the top
then emits the prefix. The path homotopy at a top root is zero, so
the other order of starting these two emissions contributes no
\(E_c\). The remaining bottom mark projects with coefficient
\(-1\) on \(r_T(c)-r_B(c)\), which cancels the sign of the first
bottom emission. This gives the last line of \eqref{eq:middle-explicit}.
All seams already present are carried along by the same near-end
insertions.

The maps commute with padding at far ends, because the incidence
forests depend only on internal words and near-end insertions commute
with far-end padding on disjoint labels. Thus they pass through
balancing. For two local contractions the homotopy is
\(H_1\otimes1+(I_1P_1)\otimes H_2\), with the graded tensor sign.
Its commutator with the differential is
\(1-(I_1P_1)\otimes(I_2P_2)\). Iterating supplies the homotopy for
three columns. This proves the requisite integral comparison to
the ordinary word chains of Section~\ref{sec:model}.
Reflection exchanges the two end algorithms, which use the same
arc indexing by reflection. At the middle raw basis it sends
\(s\) to \(-s\) and \(r\) to \(r-s\), with reflected seam words.
On the transferred middle the reflected map is obtained by applying
\(I\), raw reflection and \(P\) in order. Interchanging adjacent
column factors of degrees \(a,b\) adds the sign \((-1)^{ab}\).
These maps identify the adjacent homologies of the two orientations.

\subsection{Local primitivity and the one-interface resolution}
\label{app:primitivity}
Use a fixed finite label set and squarefree graded families. In a
tensor of coefficient groups take the direct sum over disjoint
allocations of the total support. Free seam modules on a graded
family are obtained by putting any remaining disjoint letters in
the appropriate ordered rail words. Exactness of graded families
is checked on each support. In particular a repeated-label degree
cannot enter a distinct-label total. In this appendix and in
Lemma~\ref{lem:cut}, freeness and projectivity over a seam refer
to this category.

For one rail with algebra \(A\), the augmented bimodule complex has
terms \(A\otimes k\{\text{letters}\}\otimes A\) and \(A\otimes A\),
over \(k=\mathbb Z\) or a field. The bridge differential is
\(u\otimes a\otimes v\mapsto ua\otimes v-u\otimes av\);
augmentation concatenates. At a completed word the complex is
the augmented path of its cut positions. For two rails take the
product of the two paths with the tensor signs. This gives a
free bimodule resolution of the seam algebra \(E\) of length at
most two. This augmented resolution splits as a complex on
either one side: the terminal regular module is free, and
each successive kernel is then a direct summand of a free
module. For a one-sided module \(N\) whose coefficient group on
each support is free, tensor the resolution with \(N\) on that
side. The split exactness gives a resolution of \(N\); the other
side is free in each term since its coefficients are direct
sums of copies of the coefficient groups of \(N\).
In particular \(\operatorname{Tor}_2^E(N_1,N_2)\) embeds in a
coefficient-free group for two coefficient-free modules on
opposite sides.

On the transferred end and middle complexes the degree-one
boundaries just described are incidence. Their images are the
primitive lattices of zero sums on connected components.
For degree two first use the raw word model of two stars,
cutting the two internal arcs at an end, or the one rung in the
middle. Concatenation of the cut words recovers that column
including the signs. The star maps \(X_i\to Y_i\) in degrees
one and zero have primitive images \(U_i\) by incidence and
free cokernels \(N_i=Y_i/U_i\), support by support. Each \(X_i,Y_i\)
is free over the internal cut by keeping its cut words empty in
the free generators.

For the top boundary from \(X_1\otimes_E X_2\) the two projected
images are primitive in \(Y_1\otimes_E X_2\) and
\(X_1\otimes_E Y_2\), by freeness of \(X_2,X_1\) respectively
on the cut. In the sum of those two images the signed joint
image has cokernel \(U_1\otimes_E U_2\): take the difference of
two source preimages modulo the sum of the kernels of the two
projections and use right exactness. The exact sequence from
\(0\to U_1\to Y_1\to N_1\to0\) embeds
\(\operatorname{Tor}_1^E(N_1,U_2)\) into this tensor product,
with quotient a subgroup of \(Y_1\otimes_E U_2\).
By the sequence for \(N_2\), that Tor is
\(\operatorname{Tor}_2^E(N_1,N_2)\), which is free over
\(\mathbb Z\) in the relevant grades by the path resolution.
The subgroup in the free \(Y_1\otimes_E U_2\) is free as well.
Thus the ordinary local degree-two boundary is primitive.
In each local model the exact sequence from \(H_1\) to
\(C_1/\im d_2\) to \(\im d_1\) has free right-hand term.
The contractions identify their \(H_1\), so primitivity
also holds in the transferred model. This argument supplies
the cokernel freeness used by Lemma~\ref{lem:cut}.

\subsection{Source and target indexing}\label{app:indexing}
For \(LM\) put both shared seam words on \(M\) by balancing.
The middle seam entries are top-left, top-right, bottom-left,
bottom-right. The remaining words at the outer cut stay in
the matrix. Target rows are the end words \(x,y\), the middle
kind \(T,B,E,\texttt{empty},\texttt{square}\), its labels, and
these four seam words. Middle square labels consist of the two
movers, top first, followed by the rung word. The degree-three
columns have one of these types:
\[
\begin{array}{l|l}
\text{end square and middle one}&z(x,y)\text{ with }T_a,B_a,E_a\\
\text{end one and middle square}&
\eta_1(a),\ \eta_0(a)-\eta_1(a),\ \rho_{a,b}
       \text{ with }W .
\end{array}
\]
The two singleton choices are an integral change of basis.
For the first line the column is \(d_L z\otimes e+z\otimes d_M e\).
For the second it is \(d_L e\otimes W-e\otimes d_M W\).
Transferred end outputs prepend their outward right-seam words
to the left entries of the corresponding middle rails.
These are exactly the row and column operations in
\texttt{oneColumn} and \texttt{squareColumn}. The end recursion is
\texttt{transfer}; the middle formulas are
\texttt{edgeEndpoints} and \texttt{middleD2}. See \suppref{G2,B2}.

Each shape specifies internal word lengths, mover positions,
generator kind and all cut positions. Fill its positions with
one permutation of the label set. Every basis column has a unique
shape and such an assignment; output signs come from the displayed
differential before row encoding. For \(n\) labels the singleton
lines each contribute \(\binom{n+1}{4}\) shapes: the extra letters
after choosing three movers or retained names distribute among
the rung and four seams. Pairs use four chosen names and contribute
\(\binom n4\). End squares have two internal words of length at
least two, one middle mover, three possible middle edge kinds and
four seam words. Distributing the remaining letters gives
\(3\binom n5\). Thus at eight labels the four counts are
168, 126, 126 and 70 with the incidence family first.
The \(\binom{n+1}{4}\) singleton counts agree with the closed
and nonclosed choices in the generator. The signed raw-face
checks, independent source enumeration and orbit verification
are described in \suppref{B1--B2}.

\end{document}